\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,graphicx,xcolor,microtype}
\usepackage[margin=27mm,top=27mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,array,tikz}
\definecolor{deep}{HTML}{103947}
\definecolor{sea}{HTML}{006760}
\definecolor{rust}{HTML}{A84428}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
 pdfauthor={Enyan Li},
 pdftitle={Sardines on a Lattice - The Long Way Home}]{hyperref}
\renewcommand{\arraystretch}{1.13}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}

\newcommand{\w}[1]{\mathtt{#1}}

\newcommand{\project}{\href{https://github.com/williamarendt/sardines-on-a-lattice}{\texttt{github.com/williamarendt/sardines-on-a-lattice}}}
\newcommand{\subhead}[1]{\par\medskip\noindent{\sffamily\bfseries\color{sea}#1}\par\nobreak\smallskip\noindent\ignorespaces}

\newcommand{\code}[1]{\texttt{#1}}

\newcommand{\s}{\sigma}
\newcommand{\ha}{\widehat A}
\newcommand{\hb}{\widehat B}
\newcommand{\hh}{\widehat H}
\newcommand{\cc}{\mathbf c}
\newcommand{\rr}{\mathbf r}
\newcommand{\rot}{\operatorname{rot}}
\newcommand{\pc}{P_{\rm tile}}
\newcommand{\gn}{\gcd(n,2)}
\newcommand{\qtag}{\operatorname{per}}
\newcommand{\trc}{\operatorname{tr}}
\begin{document}
\thispagestyle{plain}
\noindent{\color{rust}\sffamily\small\bfseries SARDINE CELLULAR AUTOMATA}\par
\vspace{7pt}
\noindent{\color{deep}\fontsize{30}{35}\selectfont\bfseries Sardines on a Lattice\par}
\noindent{\color{deep}\Large The Long Way Home\par}
\vspace{9pt}
\noindent{\sffamily\large\bfseries Enyan Li}\par
\nobreak\vspace{1.5pt}
\noindent{\small\sffamily East China Normal University, Shanghai\quad
\href{mailto:lienyan6@gmail.com}{lienyan6@gmail.com}}\par
\smallskip\noindent{\color{sea}\rule{\linewidth}{0.7pt}}
\begin{abstract}
How long can a binary pattern take to return on a ring of $n$ cells? Let $P(n)$ be the maximum of the least time periods for the one-dimensional Sardine rule $G$. We construct orbits whose first returns up to translation are governed by two cyclic lists. We determine their exact periods and prove that the maximum within this family is asymptotic to $9n^3/(121\gcd(n,2))$. We find exactly which rings attain a cubic upper bound for this family. The error in the leading term is $O_\epsilon(n^{2+\epsilon})$ for every $\epsilon>0$, but is not $O(n^2)$. Exponentially many orbits come within any fixed relative tolerance of the leading term on every sufficiently large ring. In particular, the ratio of a period to its shortest supporting ring is unbounded. For arbitrary orbits a finite graph calculation gives $P(n)\le 10^{n/5}$, with equality only at $n=5$. We compute $P(n)$ through $n=46$. On nineteen cells a single cycle of length 817 attracts more than $91\%$ of all initial words.
\end{abstract}
\begingroup\small
\noindent{\sffamily\bfseries\color{sea}Research process}\enspace
Enyan Li proposed the model, formulated the questions and directed the investigation. ChatGPT 6.3 Astra contributed to the mathematical analysis, proof development, implementation, experiments and writing.
\par\endgroup

\section{Nineteen cells}\label{sec:intro}
Number the cells of a ring and start with the word $x=\w{1110011100110011000}$ from Paper~II~\cite{II}. After 43 ticks the first seven cells have reappeared at the far end of the row. The other twelve have reappeared at the front.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.53cm,y=.47cm]\node[left] at (-.15,0.460) {$t=0$};
\fill[rust] (0,0.000) rectangle ++(.92,.92);
\fill[rust] (1,0.000) rectangle ++(.92,.92);
\fill[rust] (2,0.000) rectangle ++(.92,.92);
\fill[rust!11] (3,0.000) rectangle ++(.92,.92);
\fill[rust!11] (4,0.000) rectangle ++(.92,.92);
\fill[rust] (5,0.000) rectangle ++(.92,.92);
\fill[rust] (6,0.000) rectangle ++(.92,.92);
\fill[deep] (7,0.000) rectangle ++(.92,.92);
\fill[deep!11] (8,0.000) rectangle ++(.92,.92);
\fill[deep!11] (9,0.000) rectangle ++(.92,.92);
\fill[deep] (10,0.000) rectangle ++(.92,.92);
\fill[deep] (11,0.000) rectangle ++(.92,.92);
\fill[deep!11] (12,0.000) rectangle ++(.92,.92);
\fill[deep!11] (13,0.000) rectangle ++(.92,.92);
\fill[deep] (14,0.000) rectangle ++(.92,.92);
\fill[deep] (15,0.000) rectangle ++(.92,.92);
\fill[deep!11] (16,0.000) rectangle ++(.92,.92);
\fill[deep!11] (17,0.000) rectangle ++(.92,.92);
\fill[deep!11] (18,0.000) rectangle ++(.92,.92);
\node[left] at (-.15,-0.750) {$t=43$};
\fill[deep] (0,-1.210) rectangle ++(.92,.92);
\fill[deep!11] (1,-1.210) rectangle ++(.92,.92);
\fill[deep!11] (2,-1.210) rectangle ++(.92,.92);
\fill[deep] (3,-1.210) rectangle ++(.92,.92);
\fill[deep] (4,-1.210) rectangle ++(.92,.92);
\fill[deep!11] (5,-1.210) rectangle ++(.92,.92);
\fill[deep!11] (6,-1.210) rectangle ++(.92,.92);
\fill[deep] (7,-1.210) rectangle ++(.92,.92);
\fill[deep] (8,-1.210) rectangle ++(.92,.92);
\fill[deep!11] (9,-1.210) rectangle ++(.92,.92);
\fill[deep!11] (10,-1.210) rectangle ++(.92,.92);
\fill[deep!11] (11,-1.210) rectangle ++(.92,.92);
\fill[rust] (12,-1.210) rectangle ++(.92,.92);
\fill[rust] (13,-1.210) rectangle ++(.92,.92);
\fill[rust] (14,-1.210) rectangle ++(.92,.92);
\fill[rust!11] (15,-1.210) rectangle ++(.92,.92);
\fill[rust!11] (16,-1.210) rectangle ++(.92,.92);
\fill[rust] (17,-1.210) rectangle ++(.92,.92);
\fill[rust] (18,-1.210) rectangle ++(.92,.92);
\node[left] at (-.15,-1.960) {$t=817$};
\fill[rust] (0,-2.420) rectangle ++(.92,.92);
\fill[rust] (1,-2.420) rectangle ++(.92,.92);
\fill[rust] (2,-2.420) rectangle ++(.92,.92);
\fill[rust!11] (3,-2.420) rectangle ++(.92,.92);
\fill[rust!11] (4,-2.420) rectangle ++(.92,.92);
\fill[rust] (5,-2.420) rectangle ++(.92,.92);
\fill[rust] (6,-2.420) rectangle ++(.92,.92);
\fill[deep] (7,-2.420) rectangle ++(.92,.92);
\fill[deep!11] (8,-2.420) rectangle ++(.92,.92);
\fill[deep!11] (9,-2.420) rectangle ++(.92,.92);
\fill[deep] (10,-2.420) rectangle ++(.92,.92);
\fill[deep] (11,-2.420) rectangle ++(.92,.92);
\fill[deep!11] (12,-2.420) rectangle ++(.92,.92);
\fill[deep!11] (13,-2.420) rectangle ++(.92,.92);
\fill[deep] (14,-2.420) rectangle ++(.92,.92);
\fill[deep] (15,-2.420) rectangle ++(.92,.92);
\fill[deep!11] (16,-2.420) rectangle ++(.92,.92);
\fill[deep!11] (17,-2.420) rectangle ++(.92,.92);
\fill[deep!11] (18,-2.420) rectangle ++(.92,.92);\end{tikzpicture}
\caption{Three views of the same ring, cut at the same bond. Orange tracks a block of seven sites in the returning pattern. Signals can merge, so the colour carries no individual identity.}\label{fig:19}
\end{figure}
The first return time up to rotation divides 43 because updating commutes with rotation. It cannot be one tick, since the first update changes the number of occupied sites from ten to eleven. Thus it takes all 43 ticks. Each such return shifts the pattern seven places to the left. Since 19 is prime and the word is nonconstant, it takes nineteen returns to restore the original labels. The journey lasts $43\cdot19=817$ ticks.

Only 817 of the $2^{19}$ possible words lie on this cycle, yet $477{,}679$ eventually enter it. On the two neighbouring ring sizes the longest cycles last just 102 and 50 ticks. Do long journeys require a lucky choice of circumference?
\clearpage
\subsection{The rule and the two periods}
A state assigns a bit to each site of $\Z/n\Z$, with $n\ge3$. A one denotes an occupied site. Each site counts the occupied sites among its two neighbours in the old row. At count zero the site is occupied in the new row. An occupied site with exactly one occupied neighbour sends a signal left, and one with two sends right. Arrivals merge. All updates are simultaneous.

Write $\s$ for the left shift, $(\s x)_i=x_{i+1}$. For $(u,v,w,z,a)=(x_{i-2},\ldots,x_{i+2})$ the rule reads
\begin{equation}\label{eq:G}
 (Gx)_i=(\neg v\land\neg z)\lor\bigl(z\land(w\oplus a)\bigr)\lor(u\land v\land w).
\end{equation}
Paper~I~\cite{I} obtained this rule on column-constant configurations of square rule 3240. On the ring we count time only on the cycle, excluding the transient.

For a time-periodic word $x$ let $w(x)$ be its least spatial period and $p(x)$ its least time period. Its \emph{relative period} $q(x)$ is the first positive time at which $G^q x=\s^d x$ for some $d$. Since $G$ commutes with shifts, its action on rotation classes is well defined. Every return to the class occurs at a multiple of $q$, and $j$ returns translate the word by $jd$. Consequently
\begin{equation}\label{eq:order}
                       p=q\,\frac{w}{\gcd(w,d)}.
\end{equation}
A trajectory returning up to rotation is periodic from the outset by the same argument.

\subsection{Results}
Let $R(n)$ count the labelled words on cycles of $G$, and let $P(n)$ be the maximum of $p(x)$ over those words. Clearly $P(n)\le R(n)$. Write $\ell(p)$ for the least ring size realizing an attainable period $p$.

\begin{theorem}\label{th:main}
For every $n\ge3$ one has $P(n)\le 10^{n/5}$, with equality exactly at $n=5$. For every $n\ge6$ we have the stronger bound $R(n)<(999/100)^{n/5}$. In the other direction,
\[
       \liminf_{n\to\infty}\frac{\gn P(n)}{n^3}\ge\frac9{121}.
\]
In particular $P(n)/n\to\infty$ and $\sup_p p/\ell(p)=\infty$.
\end{theorem}
Sections~\ref{sec:tiles}--\ref{sec:growth} give the construction. Section~\ref{sec:upper} proves the upper bound by an integer calculation. The last supremum answers a question from Paper~II. It equals $\sup_n P(n)/n$, since each side takes the supremum of $p/n$ over all realizable pairs $(n,p)$.

The construction gives long cycles on \emph{every} sufficiently large ring. For this family we can even tell which circumferences attain the sharp cubic polynomial in Theorem~\ref{th:asymp}. The growth rate of the unrestricted maximum remains open.

\subhead{Context}
Gravner and Liu~\cite{GL} maximize temporal periods over two-neighbour rules with prescribed spatial period and alphabet size. Here we fix one binary rule and let the circumference grow. The count $R(n)$ concerns joint periodicity as in Boyle and Lee~\cite{BL}, who study surjective automata. Our rule misses every word containing $\w{0000}$~\cite{II}. We use finite automata for sets of rows, as in Wolfram~\cite{Wolfram}, and impose recurrence in several moving frames.
\clearpage
\section{Three tiles and a moving mark}\label{sec:tiles}
Put $C=\w{110}$, $D=\w{1100}$ and $S=\w{101}$. Juxtaposition denotes concatenation. In a word on the alphabet $\{A,B,H\}$ mark the first letter and expand by the following table. Write $X(W)$ for the resulting binary word, with the first bit at site zero.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
Letter & Ordinary form & Length & Marked form & Length\\
\midrule
$A$ & $CD$ & 7 & $\ha=SC$ & 6\\
$B$ & $CDD$ & 11 & $\hb=SCD$ & 10\\
$H$ & $ACA$ & 17 & $\hh=SCCA$ & 16\\
\bottomrule
\end{tabular}
\end{center}
For example, $X(HABB)=\hh ABB$ has 45 cells. Each ordinary tile starts with $A$ and ends in $D$. The unique run of three ones in a marked word locates the initial $S$. Every such word therefore has full spatial period.

\subhead{An encounter}
Call a translate of $X(HW)$ an \emph{encounter}. The mark is then on an $H$. Follow the 45-cell example from one encounter to the next and move the start of each displayed row to the mark.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.245cm,y=.27cm]\node[left] at (-.4,0.600) {$0$};
\node[right] at (45.1,0.600) {$HABB$};
\fill[rust] (0,0.000) rectangle ++(.88,1.25);
\fill[rust!11] (1,0.000) rectangle ++(.88,1.25);
\fill[rust] (2,0.000) rectangle ++(.88,1.25);
\fill[rust] (3,0.000) rectangle ++(.88,1.25);
\fill[rust] (4,0.000) rectangle ++(.88,1.25);
\fill[rust!11] (5,0.000) rectangle ++(.88,1.25);
\fill[rust] (6,0.000) rectangle ++(.88,1.25);
\fill[rust] (7,0.000) rectangle ++(.88,1.25);
\fill[rust!11] (8,0.000) rectangle ++(.88,1.25);
\fill[rust] (9,0.000) rectangle ++(.88,1.25);
\fill[rust] (10,0.000) rectangle ++(.88,1.25);
\fill[rust!11] (11,0.000) rectangle ++(.88,1.25);
\fill[rust] (12,0.000) rectangle ++(.88,1.25);
\fill[rust] (13,0.000) rectangle ++(.88,1.25);
\fill[rust!11] (14,0.000) rectangle ++(.88,1.25);
\fill[rust!11] (15,0.000) rectangle ++(.88,1.25);
\fill[sea] (16,0.000) rectangle ++(.88,1.25);
\fill[sea] (17,0.000) rectangle ++(.88,1.25);
\fill[sea!11] (18,0.000) rectangle ++(.88,1.25);
\fill[sea] (19,0.000) rectangle ++(.88,1.25);
\fill[sea] (20,0.000) rectangle ++(.88,1.25);
\fill[sea!11] (21,0.000) rectangle ++(.88,1.25);
\fill[sea!11] (22,0.000) rectangle ++(.88,1.25);
\fill[deep] (23,0.000) rectangle ++(.88,1.25);
\fill[deep] (24,0.000) rectangle ++(.88,1.25);
\fill[deep!11] (25,0.000) rectangle ++(.88,1.25);
\fill[deep] (26,0.000) rectangle ++(.88,1.25);
\fill[deep] (27,0.000) rectangle ++(.88,1.25);
\fill[deep!11] (28,0.000) rectangle ++(.88,1.25);
\fill[deep!11] (29,0.000) rectangle ++(.88,1.25);
\fill[deep] (30,0.000) rectangle ++(.88,1.25);
\fill[deep] (31,0.000) rectangle ++(.88,1.25);
\fill[deep!11] (32,0.000) rectangle ++(.88,1.25);
\fill[deep!11] (33,0.000) rectangle ++(.88,1.25);
\fill[deep] (34,0.000) rectangle ++(.88,1.25);
\fill[deep] (35,0.000) rectangle ++(.88,1.25);
\fill[deep!11] (36,0.000) rectangle ++(.88,1.25);
\fill[deep] (37,0.000) rectangle ++(.88,1.25);
\fill[deep] (38,0.000) rectangle ++(.88,1.25);
\fill[deep!11] (39,0.000) rectangle ++(.88,1.25);
\fill[deep!11] (40,0.000) rectangle ++(.88,1.25);
\fill[deep] (41,0.000) rectangle ++(.88,1.25);
\fill[deep] (42,0.000) rectangle ++(.88,1.25);
\fill[deep!11] (43,0.000) rectangle ++(.88,1.25);
\fill[deep!11] (44,0.000) rectangle ++(.88,1.25);
\node[left] at (-.4,-1.400) {$48$};
\node[right] at (45.1,-1.400) {$HBBA$};
\fill[rust] (0,-2.000) rectangle ++(.88,1.25);
\fill[rust!11] (1,-2.000) rectangle ++(.88,1.25);
\fill[rust] (2,-2.000) rectangle ++(.88,1.25);
\fill[rust] (3,-2.000) rectangle ++(.88,1.25);
\fill[rust] (4,-2.000) rectangle ++(.88,1.25);
\fill[rust!11] (5,-2.000) rectangle ++(.88,1.25);
\fill[rust] (6,-2.000) rectangle ++(.88,1.25);
\fill[rust] (7,-2.000) rectangle ++(.88,1.25);
\fill[rust!11] (8,-2.000) rectangle ++(.88,1.25);
\fill[rust] (9,-2.000) rectangle ++(.88,1.25);
\fill[rust] (10,-2.000) rectangle ++(.88,1.25);
\fill[rust!11] (11,-2.000) rectangle ++(.88,1.25);
\fill[rust] (12,-2.000) rectangle ++(.88,1.25);
\fill[rust] (13,-2.000) rectangle ++(.88,1.25);
\fill[rust!11] (14,-2.000) rectangle ++(.88,1.25);
\fill[rust!11] (15,-2.000) rectangle ++(.88,1.25);
\fill[deep] (16,-2.000) rectangle ++(.88,1.25);
\fill[deep] (17,-2.000) rectangle ++(.88,1.25);
\fill[deep!11] (18,-2.000) rectangle ++(.88,1.25);
\fill[deep] (19,-2.000) rectangle ++(.88,1.25);
\fill[deep] (20,-2.000) rectangle ++(.88,1.25);
\fill[deep!11] (21,-2.000) rectangle ++(.88,1.25);
\fill[deep!11] (22,-2.000) rectangle ++(.88,1.25);
\fill[deep] (23,-2.000) rectangle ++(.88,1.25);
\fill[deep] (24,-2.000) rectangle ++(.88,1.25);
\fill[deep!11] (25,-2.000) rectangle ++(.88,1.25);
\fill[deep!11] (26,-2.000) rectangle ++(.88,1.25);
\fill[deep] (27,-2.000) rectangle ++(.88,1.25);
\fill[deep] (28,-2.000) rectangle ++(.88,1.25);
\fill[deep!11] (29,-2.000) rectangle ++(.88,1.25);
\fill[deep] (30,-2.000) rectangle ++(.88,1.25);
\fill[deep] (31,-2.000) rectangle ++(.88,1.25);
\fill[deep!11] (32,-2.000) rectangle ++(.88,1.25);
\fill[deep!11] (33,-2.000) rectangle ++(.88,1.25);
\fill[deep] (34,-2.000) rectangle ++(.88,1.25);
\fill[deep] (35,-2.000) rectangle ++(.88,1.25);
\fill[deep!11] (36,-2.000) rectangle ++(.88,1.25);
\fill[deep!11] (37,-2.000) rectangle ++(.88,1.25);
\fill[sea] (38,-2.000) rectangle ++(.88,1.25);
\fill[sea] (39,-2.000) rectangle ++(.88,1.25);
\fill[sea!11] (40,-2.000) rectangle ++(.88,1.25);
\fill[sea] (41,-2.000) rectangle ++(.88,1.25);
\fill[sea] (42,-2.000) rectangle ++(.88,1.25);
\fill[sea!11] (43,-2.000) rectangle ++(.88,1.25);
\fill[sea!11] (44,-2.000) rectangle ++(.88,1.25);
\node[left] at (-.4,-3.400) {$91$};
\node[right] at (45.1,-3.400) {$HBAB$};
\fill[rust] (0,-4.000) rectangle ++(.88,1.25);
\fill[rust!11] (1,-4.000) rectangle ++(.88,1.25);
\fill[rust] (2,-4.000) rectangle ++(.88,1.25);
\fill[rust] (3,-4.000) rectangle ++(.88,1.25);
\fill[rust] (4,-4.000) rectangle ++(.88,1.25);
\fill[rust!11] (5,-4.000) rectangle ++(.88,1.25);
\fill[rust] (6,-4.000) rectangle ++(.88,1.25);
\fill[rust] (7,-4.000) rectangle ++(.88,1.25);
\fill[rust!11] (8,-4.000) rectangle ++(.88,1.25);
\fill[rust] (9,-4.000) rectangle ++(.88,1.25);
\fill[rust] (10,-4.000) rectangle ++(.88,1.25);
\fill[rust!11] (11,-4.000) rectangle ++(.88,1.25);
\fill[rust] (12,-4.000) rectangle ++(.88,1.25);
\fill[rust] (13,-4.000) rectangle ++(.88,1.25);
\fill[rust!11] (14,-4.000) rectangle ++(.88,1.25);
\fill[rust!11] (15,-4.000) rectangle ++(.88,1.25);
\fill[deep] (16,-4.000) rectangle ++(.88,1.25);
\fill[deep] (17,-4.000) rectangle ++(.88,1.25);
\fill[deep!11] (18,-4.000) rectangle ++(.88,1.25);
\fill[deep] (19,-4.000) rectangle ++(.88,1.25);
\fill[deep] (20,-4.000) rectangle ++(.88,1.25);
\fill[deep!11] (21,-4.000) rectangle ++(.88,1.25);
\fill[deep!11] (22,-4.000) rectangle ++(.88,1.25);
\fill[deep] (23,-4.000) rectangle ++(.88,1.25);
\fill[deep] (24,-4.000) rectangle ++(.88,1.25);
\fill[deep!11] (25,-4.000) rectangle ++(.88,1.25);
\fill[deep!11] (26,-4.000) rectangle ++(.88,1.25);
\fill[sea] (27,-4.000) rectangle ++(.88,1.25);
\fill[sea] (28,-4.000) rectangle ++(.88,1.25);
\fill[sea!11] (29,-4.000) rectangle ++(.88,1.25);
\fill[sea] (30,-4.000) rectangle ++(.88,1.25);
\fill[sea] (31,-4.000) rectangle ++(.88,1.25);
\fill[sea!11] (32,-4.000) rectangle ++(.88,1.25);
\fill[sea!11] (33,-4.000) rectangle ++(.88,1.25);
\fill[deep] (34,-4.000) rectangle ++(.88,1.25);
\fill[deep] (35,-4.000) rectangle ++(.88,1.25);
\fill[deep!11] (36,-4.000) rectangle ++(.88,1.25);
\fill[deep] (37,-4.000) rectangle ++(.88,1.25);
\fill[deep] (38,-4.000) rectangle ++(.88,1.25);
\fill[deep!11] (39,-4.000) rectangle ++(.88,1.25);
\fill[deep!11] (40,-4.000) rectangle ++(.88,1.25);
\fill[deep] (41,-4.000) rectangle ++(.88,1.25);
\fill[deep] (42,-4.000) rectangle ++(.88,1.25);
\fill[deep!11] (43,-4.000) rectangle ++(.88,1.25);
\fill[deep!11] (44,-4.000) rectangle ++(.88,1.25);
\node[left] at (-.4,-5.400) {$134$};
\node[right] at (45.1,-5.400) {$HABB$};
\fill[rust] (0,-6.000) rectangle ++(.88,1.25);
\fill[rust!11] (1,-6.000) rectangle ++(.88,1.25);
\fill[rust] (2,-6.000) rectangle ++(.88,1.25);
\fill[rust] (3,-6.000) rectangle ++(.88,1.25);
\fill[rust] (4,-6.000) rectangle ++(.88,1.25);
\fill[rust!11] (5,-6.000) rectangle ++(.88,1.25);
\fill[rust] (6,-6.000) rectangle ++(.88,1.25);
\fill[rust] (7,-6.000) rectangle ++(.88,1.25);
\fill[rust!11] (8,-6.000) rectangle ++(.88,1.25);
\fill[rust] (9,-6.000) rectangle ++(.88,1.25);
\fill[rust] (10,-6.000) rectangle ++(.88,1.25);
\fill[rust!11] (11,-6.000) rectangle ++(.88,1.25);
\fill[rust] (12,-6.000) rectangle ++(.88,1.25);
\fill[rust] (13,-6.000) rectangle ++(.88,1.25);
\fill[rust!11] (14,-6.000) rectangle ++(.88,1.25);
\fill[rust!11] (15,-6.000) rectangle ++(.88,1.25);
\fill[sea] (16,-6.000) rectangle ++(.88,1.25);
\fill[sea] (17,-6.000) rectangle ++(.88,1.25);
\fill[sea!11] (18,-6.000) rectangle ++(.88,1.25);
\fill[sea] (19,-6.000) rectangle ++(.88,1.25);
\fill[sea] (20,-6.000) rectangle ++(.88,1.25);
\fill[sea!11] (21,-6.000) rectangle ++(.88,1.25);
\fill[sea!11] (22,-6.000) rectangle ++(.88,1.25);
\fill[deep] (23,-6.000) rectangle ++(.88,1.25);
\fill[deep] (24,-6.000) rectangle ++(.88,1.25);
\fill[deep!11] (25,-6.000) rectangle ++(.88,1.25);
\fill[deep] (26,-6.000) rectangle ++(.88,1.25);
\fill[deep] (27,-6.000) rectangle ++(.88,1.25);
\fill[deep!11] (28,-6.000) rectangle ++(.88,1.25);
\fill[deep!11] (29,-6.000) rectangle ++(.88,1.25);
\fill[deep] (30,-6.000) rectangle ++(.88,1.25);
\fill[deep] (31,-6.000) rectangle ++(.88,1.25);
\fill[deep!11] (32,-6.000) rectangle ++(.88,1.25);
\fill[deep!11] (33,-6.000) rectangle ++(.88,1.25);
\fill[deep] (34,-6.000) rectangle ++(.88,1.25);
\fill[deep] (35,-6.000) rectangle ++(.88,1.25);
\fill[deep!11] (36,-6.000) rectangle ++(.88,1.25);
\fill[deep] (37,-6.000) rectangle ++(.88,1.25);
\fill[deep] (38,-6.000) rectangle ++(.88,1.25);
\fill[deep!11] (39,-6.000) rectangle ++(.88,1.25);
\fill[deep!11] (40,-6.000) rectangle ++(.88,1.25);
\fill[deep] (41,-6.000) rectangle ++(.88,1.25);
\fill[deep] (42,-6.000) rectangle ++(.88,1.25);
\fill[deep!11] (43,-6.000) rectangle ++(.88,1.25);
\fill[deep!11] (44,-6.000) rectangle ++(.88,1.25);\end{tikzpicture}
\caption{The four encounter rows in one relative period. Time is on the left. The marked $H$ is orange, the single $A$ is green and the two copies of $B$ are dark blue. The highlighted $A$ occupies each of the three gaps in turn.}\label{fig:45}
\end{figure}

During the first passage $HAB$ changes to $BAH$ and the mark advances to the remaining $B$. Reading from the mark, we now see $BBAH$. Three ordinary moves take us to $HBBA$. The times and rightward displacements, both measured in the original frame, are
\begin{center}
\begin{tabular}{@{}llrr@{}}
\toprule
Start & Next encounter & Ticks & Right shift\\
\midrule
$HABB$ & $HBBA$ & $25+9+9+5=48$ & $10+6=16$\\
$HBBA$ & $HBAB$ & $20+9+5+9=43$ & $8+6=14$\\
$HBAB$ & $HABB$ & $20+5+9+9=43$ & $8+6=14$\\
\bottomrule
\end{tabular}
\end{center}
The total shift is 44 places right, or one place left. Once we exclude earlier returns, \eqref{eq:order} gives $134\cdot45=6030$ ticks. Section~\ref{sec:census} shows that this is the maximum on 45 cells.

The next two pages establish the moves and exclude a return between encounters. Multiple copies of $H$ will then allow the order of the encounters and the sizes of the gaps to change independently.
\clearpage
\section{Six local calculations}\label{sec:moves}
Move the observer one cell left at each tick. The rule in this frame is $F=\s^{-1}G$. For $(u,v,w,z,a)=(x_{i-3},\ldots,x_{i+1})$ it has the form
\begin{equation}\label{eq:F}
 (Fx)_i=(\neg v\land\neg z)\lor\bigl(z\land(w\oplus a)\bigr)\lor(u\land v\land w).
\end{equation}
Any cyclic concatenation of $C,D$ is stationary in this frame. More precisely, let the ring read $YZ$, where $Y$ ends in zero and $Z$ is a nonempty concatenation of $C,D$ ending in $D$. Then $F$ leaves $Z$ unchanged for one tick. Each one in $Z$ belongs to a pair with an empty site on the other side. For every zero in $Z$ the bit two places to its left is one, and the preceding three bits are not all one. These statements hold at both ends of $Z$.

It follows that we can evolve $Y$ with fixed exterior bits $\w{100}\,Y\,\w{1}$ for as long as its last bit stays zero. Put
\[
 V=\w{111001010110},\qquad M=SC=\w{101110},\qquad
 E=SCCC\w{1}=\w{1011101101101}.
\]
An encounter must contain $E$.

\begin{lemma}[Window calculation]\label{lem:win}
In Table~\ref{tab:win} every intermediate and final window ends in zero. The last column lists exactly the strictly intermediate times when $M$ occurs. At each such occurrence at least 13 bits remain from its start, and the first 13 differ from $E$.
\end{lemma}
\begin{table}[htbp]\centering
\caption{All updates are in the moving frame. The six rows require 64 window updates in total.}\label{tab:win}
\begin{tabular}{@{}clrrlc@{}}
\toprule
 & Initial window & Width & Ticks & Final window & Times containing $M$\\
\midrule
1 & $\ha A$ & 13 & 5 & $A SC$ & none\\
2 & $\hb A$ & 17 & 9 & $B SC$ & none\\
3 & $\hh B A$ & 34 & 20 & $B H SC$ & $6,8,11$\\
4 & $\hh A A$ & 30 & 15 & $B A V$ & $6,8,11$\\
5 & $V A$ & 19 & 5 & $A V$ & $1,3$\\
6 & $V D A$ & 23 & 10 & $H SC$ & $1,3$\\
\bottomrule
\end{tabular}
\end{table}
\begin{proof}
For each row take its initial window $Y$. At every tick set $a=\w{100}\,Y\,\w{1}$. For $j=0,\ldots,|Y|-1$ evaluate \eqref{eq:F} on $a_j,\ldots,a_{j+4}$ and concatenate the answers to make the next $Y$. Check the last bit after each step. Before the final step scan each new row for $M$ and compare the length-13 strings starting there with $E$. For example, the first row of the table gives
\[
\begin{array}{ccc}
\w{1011101101100}&\longrightarrow\w{0110111101100}&\longrightarrow\w{1110100111100}\\
\w{1011010100110}&\longrightarrow\w{0111001010110}&\longrightarrow\w{1101100101110}.
\end{array}
\]
The second line continues the first. The file \code{windows.txt} lists all six calculations.
\end{proof}
No $M$ can cross a window boundary. Its triple lies inside $Y$, since both ends are separated from the exterior pairs by zeros. The preceding $\w{10}$ cannot come from the last two exterior bits $\w{00}$, and the triple is followed by a zero inside $Y$.
\clearpage
\subsection{Passing a tile}
We work with words containing at least one $H$ and at least one $B$. In the identities below $W$ denotes the remaining letters, which may include further copies of $H$. An ordinary move starts at a marked $A$ or $B$.

\begin{lemma}\label{lem:moves}
The ordinary moves are
\begin{equation}\label{eq:ordinary}
 G^5 X(AW)=\s^{-2}X(WA),\qquad G^9 X(BW)=\s^{-2}X(WB).
\end{equation}
For $c\ge0$ the move beginning at an encounter is
\begin{equation}\label{eq:cross}
 G^{5(c+4)}X(HA^c BW)=\s^{-2(c+4)}X(WBA^c H).
\end{equation}
No strictly intermediate row of any move is an encounter.
\end{lemma}
\begin{proof}
For \eqref{eq:ordinary}, the next ordinary tile starts with $A$. Write the ordinary expansion of $W$ as $AZ$. The remainder $Z$ is nonempty and ends in $D$, since $W$ contains an $H$. Rows 1 and 2 of Table~\ref{tab:win} give $A SC Z$ and $B SC Z$ in the moving frame. The string $SCZ$ is precisely the marked expansion of $W$. Converting the shifts back to the ring gives $7-5=11-9=2$ places right.

For \eqref{eq:cross}, first suppose $W$ is nonempty and write its expansion as $AZ$. When $c=0$ and $Z$ is nonempty, row 3 gives $\hh B A Z\to B H SC Z$. When $c\ge1$, write $B=AD$ and use rows 4, 5 and 6 in order.
\[
\begin{aligned}
 \hh A^c B A Z&=\hh A A\,A^{c-1}D A Z
     &&\xrightarrow{15} B A V A^{c-1}D A Z\\
     &&&\xrightarrow{5(c-1)} B A^c V D A Z\\
     &&&\xrightarrow{10} B A^c H SC Z .
\end{aligned}
\]
Each repetition of row 5 passes $V$ across one $A$. Even if $Z$ is empty, the last two operations have a fixed exterior supplied by the already completed prefix. The block $BA^cH$ has length $28+7c$. Subtracting $20+5c$ ticks leaves $2(c+4)$ places right.

If $W$ is empty and $c\ge1$, the first two operations leave $B A^c V D$. Borrow the first $A$ of the leading $B=AD$ across the seam. Row 6 replaces $VDA$ by $HSC$, leaving $HSCDA^c$ as read from the old start of $V$. Now $SCD=\hb$, and the new mark starts at offset $11+7c+17$ as required.

The remaining cases have $c=0$ and $W$ empty or $A$. On these 27- and 34-cell rings, iterate \eqref{eq:F} with cyclic indices for 20 ticks. The final word is $\s^{-28}X(WBH)$ in each case and $E$ is absent at ticks 1 through 19.

For all other cases Lemma~\ref{lem:win} excludes $E$ within a move. At the joins between rows 4, 5 and 6, $V$ contains no $M$ and the remaining tiles are ordinary. After the unique $M$ we see $CD$ at a marked $A$ and $D$ at a marked $B$. Both exclude $E$.
\end{proof}
\clearpage
\section{The return map on two lists}\label{sec:lists}
Delete the $A$'s from an encounter word, leaving $m$ letters, of which $h$ are $H$ and $m-h$ are $B$. Call their positions slots, numbered from the marked $H$ at slot zero. Put $c_j$ copies of $A$ after slot $j$, and set $s=\sum c_j$. In the cyclic list of slots let $d_0,\ldots,d_{h-1}$ be the successive distances between $H$'s, counting forward from the mark. For one $H$ the sole distance is $m$.

Add one to the \emph{last} distance. The two lists and the ring length are
\begin{equation}\label{eq:lists}
\begin{split}
  \rr&=(d_0,\ldots,d_{h-2},d_{h-1}+1),\qquad \sum r_i=m+1,\\
  \cc&=(c_0,\ldots,c_{m-1}),\qquad n=11m+6h+7s-1 .
\end{split}
\end{equation}
We require $1\le h<m$ and every $r_i\ge2$. Thus the last $H$ may stand immediately before the first in the slot order. All other successive $H$'s have at least one intervening $B$. These conditions define the \emph{tile family}. Every pair of lists satisfying them and \eqref{eq:lists}, with $c_j\ge0$, specifies one marked word.

For example, $HABHBB$ has slots $HBHBB$. The distances are 2 and 3, hence $\rr=(2,4)$. The only $A$ follows slot zero, so $\cc=(1,0,0,0,0)$.

\begin{proposition}\label{prop:map}
Let $\rot$ shift a list one entry left. From an encounter, put $r=r_0$ and $u=\sum_{j=0}^{r-1} c_{j\bmod m}$. The first following encounter has lists
\[
              \bigl(\rot\rr,\ \rot^{\,r}\cc\bigr).
\]
It occurs after $5(u+4)+9(r-2)$ ticks, with rightward displacement $2(u+r+2)$ relative to its marked representative.
\end{proposition}
\begin{proof}
For $h>1$, the marked $H$ exchanges places with the following $B$ across the $c_0$ copies of $A$ by \eqref{eq:cross}. The intervening gaps stay in their original slots. The mark continues past the $c_1$ copies of $A$ and then through $r-2$ ordinary $B$'s and their gaps, until it reaches the next $H$. The old first distance has decreased by one and the old last distance has increased by one. Reading from the new mark moves the decreased distance to the end. Adding one there gives exactly $\rot\rr$. The gap list advances by $r$ slots.

For $h=1$ the next $H$ is the same one, now one slot farther on. We read $m+1$ slots, counting $c_0$ twice. This is precisely $r=m+1$. In both cases the special move costs $5(c_0+4)$ ticks, and the ordinary moves cost $5(u-c_0)+9(r-2)$. Adding their shifts gives the stated displacement. Lemma~\ref{lem:moves} excludes intervening encounters.
\end{proof}

\subhead{Why the lists are observable}
The unique triple identifies $S$ and hence the start of $\hh$. After reading $\hh$, parse the remaining pairs into $C,D$ according to the number of following zeros. Record the number of $D$'s after each $C$ up to the next $C$ or the end. The tiles $A,B,H$ give respectively $(1),(2),(1,0,1)$. Every zero forces its two partners, so the parsing is unique. Two encounter words agree up to translation exactly when both lists agree.
\clearpage
\subsection{The least period}
For a list $v$ let $\qtag(v)$ be its least positive rotation fixing it, measured in entries. We call $v$ primitive when this equals its length. A list of one entry is primitive.

\begin{theorem}[Two-list formula]\label{th:lists}
Let $a=\qtag(\rr)$, $b=\qtag(\cc)$ and $\eta=hm/(ab)$. Put
\[
       K=m(m+2h+s+1)+s,\qquad
       T=m(9m+2h+5s+9)+5s .
\]
The first return to the original shape occurs after $ab$ encounters, counting the return and excluding the start. Both $K$ and $T$ are divisible by $\eta$. With $k=K/\eta$ the relative and absolute periods of the initial word $x$ are
\begin{equation}\label{eq:main}
     q=T/\eta,\qquad G^q x=\s^{-2k}x,\qquad
     p=\frac{nq}{\gcd(n,2k)} .
\end{equation}
\end{theorem}
\begin{proof}
The distance list returns precisely after multiples of $a$ encounters. In $a$ encounters the gap list has advanced by
\[
                     v=\sum_{i=0}^{a-1}r_i=\frac{a(m+1)}h .
\]
Since $v$ divides $m+1$ and $b$ divides $m$, they are coprime. The first simultaneous return thus takes $ab$ encounters. The observability argument and the exclusion of earlier encounters turn this into a least return of binary words up to translation.

To calculate its cost, go on for $hm$ encounters. The distance list runs through $m$ full turns, contributing $m(m+1)$ slots. The gap readings are consecutive by Proposition~\ref{prop:map}, so they cover the gap list $m+1$ times. Summing the time and half the rightward displacement gives
\[
\begin{aligned}
 5\bigl((m+1)s+4hm\bigr)+9\bigl(m(m+1)-2hm\bigr)&=T,\\
 (m+1)s+m(m+1)+2hm&=K .
\end{aligned}
\]
These are $\eta$ repetitions of exactly the same return, including the integer costs. Divide by $\eta$ and apply \eqref{eq:order} with $w=n$.
\end{proof}

\subhead{A factor of two on the same ring}
The two words below have $m=5$, $h=2$, $s=1$ and $n=73$. Only the spacing of the two $H$'s changes. The shorter distance period halves the relative period. The translations in both examples have order 73.
\begin{center}
\begin{tabular}{@{}lccccrr@{}}
\toprule
Word & $\rr$ & $\cc$ & $ab$ & $q$ & Left shift & $p$\\
\midrule
$HABHBB$ & $(2,4)$ & $(1,0,0,0,0)$ & 10 & 320 & 34 & 23,360\\
$HABBHB$ & $(3,3)$ & $(1,0,0,0,0)$ & 5 & 160 & 17 & 11,680\\
\bottomrule
\end{tabular}
\end{center}
The proof also shows that one orbit up to translation visits every pair of rotations of its two lists. Hence the orbits up to translation are indexed by independent cyclic classes of the two lists.
\clearpage
\section{How large can the tile periods be?}\label{sec:growth}
Write $\pc(n)$ for the largest least period in the tile family on $n$ cells, taking zero if no member fits. The examples on 19 and 29 cells lie outside this family. We first repeat a single block.

\subhead{An eleven-cell extension}
Take the word $HAB^j$, $j\ge1$. It expands to
\[
 x_j=\underbrace{\w{10111011011011001101100}}_{23\ {\rm cells}}\,
             \bigl(\underbrace{\w{11011001100}}_{11\ {\rm cells}}\bigr)^j .
\]
Here $h=1$, $m=j+1$ and the gap list has a single one, so $\eta=1$. Equation~\eqref{eq:main} becomes
\[
 n=11j+23,\qquad K=j^2+6j+6,\qquad q=9j^2+34j+30.
\]
Since $121K=n^2+20n-263$, the divisor $\gcd(n,2K)$ divides 526. Along this sequence alone, $p/n\ge q/526$ is unbounded. At $j=100$ the first relative return takes 93,430 ticks and shifts the word 125 places left on 1,123 cells. The least time period is 104,921,890.

\begin{theorem}\label{th:asymp}
For $n\ge27$ put $J(n)=9n^2-40n-211$. Then
\[
         \gn\,\pc(n)\le nJ(n)/121,
\]
with equality precisely for $n\equiv1\pmod{11}$ and $263\nmid n$. For every $\epsilon>0$ we have $\gn\,\pc(n)=9n^3/121+O_\epsilon(n^{2+\epsilon})$.
\end{theorem}
\begin{proof}
If $s=0$ then $\eta\ge m$ and $q\le 9m+2h+9\le n+4<J(n)/121$. For $s\ge1$ set $u=h-1$, $v=s-1$ and $z=6u+7v$. Expanding gives
\begin{equation}\label{eq:loss}
 J(n)-121T=11m(86u+71v)+9z^2+1056u+627v .
\end{equation}
Thus $121q\le121T\le J(n)$. By \eqref{eq:main} equality in the period bound requires $h=s=1$. This is exactly the extension above up to the choice of gap. Here $\eta=1$ and $\gcd(n,2K)=\gn$ precisely when $263\nmid n$, since $121K=n^2+20n-263$ and $11\nmid n$. For $n\ge27$ this extension fits exactly when $n\equiv1\bmod 11$.

\subhead{Fitting every large circumference}
For the lower bound use one $H$, $j$ letters $B$ and $s\ge1$ letters $A$. Put all $A$'s in one gap so that $\eta=1$. We have
\begin{equation}\label{eq:js}
\begin{aligned}
 n&=11j+7s+16,\qquad K=(j+2)(j+s+3)-2,\\
 q&=9j^2+5js+29j+10s+20 .
\end{aligned}
\end{equation}
Choose $1\le s_0\le11$ uniquely so that $j_0=(n-16-7s_0)/11$ is an integer. For $n\ge115$, $j_0\ge2$. Already this choice gives a uniform cubic bound. Indeed
\[
          121K=n^2+(23-3s)n-(28s^2+95s+140)
\]
gives $\gcd(n,2K)\le9146$ at $s=s_0$. Hence $P(n)\ge9n(n-93)^2/(121\cdot9146)$.
\clearpage
\subhead{Keeping the full translation order}
To obtain the leading constant it suffices to consider $0<\epsilon<1$. Set
\[
       j=j_0-7t,\qquad s=s_0+11t,\qquad
       0\le t\le\lfloor n^\epsilon\rfloor .
\]
For large $n$ these choices keep $j$ positive and preserve $n$. For even $n$ the sum $j+s$ is even, so $K$ has the parity of $j$. Restrict $t$ to the parity giving odd $j$. This prevents any extra factor of two in $\gcd(n,2K)$.

For each odd prime $\ell\mid n$, the condition $K(t)\equiv0\bmod\ell$ excludes at most two residue classes. The quadratic coefficient is $-28$. At $\ell=7$ the polynomial is linear or the nonzero constant $-2$. Reindexing an arithmetic progression of step two preserves the count of excluded classes.

Let $L\asymp n^\epsilon$ be the number of remaining candidates before the odd prime tests. Write $\rho_\ell\le2$ for the numbers of excluded classes and $u$ for the number of these primes. The Chinese remainder theorem and inclusion-exclusion leave at least
\[
 L\prod_{\ell}\left(1-\frac{\rho_\ell}{\ell}\right)-
 \prod_{\ell}(1+\rho_\ell)\ \ge\ L\,3^{-u}-3^u
\]
candidates. Each intersection of specified classes has counting error less than one. Also $9^u=O_\epsilon(n^{\epsilon/2})$, since $9\le\ell^{\epsilon/2}$ except at finitely many primes. The lower bound is positive for all large $n$. Thus some choice gives $\gcd(n,2K)=\gn$. With $j=n/11+O(n^\epsilon)$ and $s=O(n^\epsilon)$, equation~\eqref{eq:js} completes the proof.
\end{proof}

\subsection{Many long orbits on the same ring}
\begin{corollary}\label{cor:many}
For each $\delta>0$ there is $\gamma>0$ such that every sufficiently large ring has at least $2^{\gamma n}$ temporal orbits, distinct even up to spatial translation, with
\[
                     p\ge\left(\frac9{121}-\delta\right)\frac{n^3}{\gn}.
\]
\end{corollary}
\begin{proof}
Choose $0<\theta<1$ so small that $(9+5\theta)/(11+7\theta)^2>9/121-\delta$. In \eqref{eq:js} start with the largest $j_0\le(n-16)/(11+7\theta)$ giving an integral $s_0$. Only one residue modulo seven is required, so $s_0=\theta j_0+O(1)$. Apply the preceding sieve with $\epsilon=1/2$. We still have $s/j\to\theta$ and now $\gcd(n,2K)=\gn$. Every primitive gap list of this size and sum meets the period bound.

Set $v=\lfloor s/2\rfloor$. Choose $c_1,\ldots,c_v$ freely in $\{0,1\}$, set all later entries to zero and put the remaining sum in $c_0$. For large $n$, $v\le j$ and $c_0>1$. Its unique maximum makes each list primitive and distinguishes the $2^v$ cyclic classes. Theorem~\ref{th:lists} separates their orbits, and $v/n\to\theta/(22+14\theta)>0$.
\end{proof}
\clearpage
\subsection{Why the error cannot be quadratic}\label{sec:loss}
The polynomial bound is attained infinitely often. How far below it can the maximum fall on other rings?

\begin{theorem}\label{th:gap}
Write $g=\gn$ and define
\[
       \Delta(n)=\frac{9n^3/121-g\pc(n)}{n^2}.
\]
Then $\liminf_{n\to\infty}\Delta(n)=40/121$. For some constant $c>0$ there are infinitely many $n$ with $\Delta(n)\ge c\sqrt{\log n}$. In particular the error in Theorem~\ref{th:asymp} is not $O(n^2)$.
\end{theorem}
\begin{proof}
The polynomial bound gives $\Delta(n)\ge(40+211/n)/121$, with equality for infinitely many $n$. For the second assertion let $L\ge3$ be an integer and choose
\[
     n=2\operatorname{lcm}\{d:1\le d\le128L^2,\ 11\nmid d\}.
\]
In particular $11\nmid n$. Take a word attaining $\pc(n)$, which exists for large $L$.

When $s=0$ we have $q\le n+4$. If $s\ge1$ and either $\eta>1$ or $\gcd(n,2k)>g$, then \eqref{eq:main} gives $g\pc(n)\le nJ(n)/242$. In these cases $\Delta(n)$ grows at least linearly in $n$, and $n\ge L^2$. We can thus assume $s\ge1$, $\eta=1$ and $\gcd(n,2K)=g$.

Suppose that $h+s\le L$. Eliminating $m$ from $K$ gives
\[
\begin{aligned}
 121K &= n^2+(10h-3s+13)n-D,\\
 D &=96h^2+136hs+28s^2+56h-41s-12 .
\end{aligned}
\]
Here $2\le D\le128L^2$ and $D\equiv n^2\bmod 11$, so $11\nmid D$. Our choice of $n$ ensures $2D\mid n$. Hence $D\mid121K$ and $D\mid K$, forcing $\gcd(n,2K)\ge2D>g$, a contradiction.

We are left with $h+s>L$. In \eqref{eq:loss} we have $6(u+v)\le z\le7(u+v)$ and $n=11m+12+z$. Consequently
\[
     J(n)-121T\ge40n(u+v),\qquad
     \Delta(n)\ge\frac{40}{121}(h+s-1)\ge\frac{40L}{121}.
\]
Finally $\log n=O(L^2)$. Indeed, for $M_a=\operatorname{lcm}(1,\ldots,a)$ one has $M_{2a}\mid M_a\binom{2a}{a}$. Each prime has at most one power in $(a,2a]$, and such a power contributes a factor of that prime to the binomial coefficient by the factorial formula. Iterating at powers of two and using $\binom{2a}{a}\le4^a$ gives $\log M_a=O(a)$. This proves the assertion.
\end{proof}

\subhead{The first loss of a factor of 263}
For fixed $m,h,s$ one can maximize $p$ by putting all $m+1-2h$ excess units in one entry of $\rr$ and all $s$ units in one entry of $\cc$. Each list is then primitive unless forced to be constant. Any other choice multiplies $\eta$ by an integer $e$ and divides $q$ and $k$ by $e$. Thus the new period divides the old one, since $\gcd(n,2k)/\gcd(n,2k/e)$ divides $e$.

The first multiple of 263 along the eleven-cell extension is $n=2630$. The word $HAB^{237}$ has $q=513{,}609$ but the translation has order only five. Checking the feasible triples gives $\pc(2630)=664{,}430{,}050$ at $(m,h,s)=(235,3,4)$. The relative period falls to $505{,}270$ and the translation order rises to $1{,}315$.
\clearpage
\section{An upper bound for arbitrary orbits}\label{sec:upper}
Every periodic state on the ring occurs in a doubly periodic space-time array. A short piece of a row must therefore lie on a cycle in every direction in which we read the array. This gives a finite test independent of the circumference.

\subsection{Six graphs on the same set of windows}
For $k\ge6$, let $\Phi(u)$ be the length-$(k-4)$ word obtained by evaluating \eqref{eq:G} on each five consecutive bits of a $k$-bit word $u$. Write $u[i:j]$ for the substring starting at $i$ and stopping just before $j$, with indices starting at zero. Given a set of candidate $k$-bit words, form six directed graphs. The following edges correspond to a word $u$.
\begin{align*}
 \text{space}\qquad & u[0:k-1]\longrightarrow u[1:k],\\
 \text{time at offset }i\qquad & u[i:i+k-4]\longrightarrow \Phi(u),
                                         \quad i=0,1,2,3,4 .
\end{align*}
Delete a word if its edge in any of the six graphs has endpoints in different strongly connected components. Recompute and repeat until no deletion occurs. Begin at width 6 with all 64 words. At the next width take exactly the words whose prefix and suffix of the previous width both survived. Continue through width 27.

\begin{lemma}\label{lem:prune}
Every window of a periodic ring orbit survives at every width, including windows longer than the circumference.
\end{lemma}
\begin{proof}
Read the array periodically in both coordinates. The spatial edges for successive starting sites form a closed walk. For the time graph at offset $i$, take a window starting at site $j$ at time $t$. Its output starts at $j+2$ at time $t+1$. To match this with the next source, take the new window at $j+2-i$. Thus the edges along step $(2-i,1)$ close after finitely many repetitions. Each actual edge lies on a cycle as long as all actual windows are present. This proves the assertion by induction over deletions and extensions.
\end{proof}

\subhead{Projection and compression}
Take the 23-bit prefixes of the surviving 27-bit words as states. On reading bit $b$, drop the first bit and append $b$ if the result is another state. Otherwise the transition is missing. Start with all states in one class. Refine each class by the ordered pair of successor classes for bits zero and one, assigning a separate symbol to a missing transition. Repeat to stability and use one vertex per final class. Keep both edges if the two labels have the same destination.

A labelled periodic row gives a closed walk of length $n$ in this graph. Start the walk with the window immediately preceding site zero, so that the edge labels recover the word in its original order. This remains true after compression. If $\mathsf{A}$ is the resulting adjacency matrix with edge multiplicities, we obtain
\begin{equation}\label{eq:trace}
                         R(n)\le\trc(\mathsf{A}^n).
\end{equation}
Every edge records the bit read, so different labelled words give different walks. The inequality allows extra walks that never occur on a periodic orbit.
\clearpage
\subsection{An integer certificate}
\begin{proposition}[Finite calculation]\label{prop:cert}
The compressed graph has two strongly connected components, one a directed four-cycle and the other with adjacency matrix $\mathsf{B}$ of order 4,962. The first inequality below holds entrywise. The second compares integers.
\begin{align}
       100\mathsf{B}^{85}&\le999\mathsf{B}^{80},\label{eq:step}\\
       100^r\bigl(\trc(\mathsf{B}^r)+4\bigr)^5&<999^r\qquad(25\le r\le84).\label{eq:base}
\end{align}
\end{proposition}
\begin{proof}
Apply the six graph tests of Section~\ref{sec:upper}. Some intermediate counts are
\begin{center}\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
Width & 8 & 12 & 16 & 20 & 24 & 27\\
\midrule
Candidates & 256 & 1,801 & 9,455 & 54,902 & 310,202 & 1,146,730\\
Retained & 208 & 1,499 & 8,702 & 52,173 & 301,184 & 1,122,212\\
\bottomrule
\end{tabular}
\end{center}
The projection gives 181,324 states. Refinement gives 4,966 classes and 8,246 labelled edges. The large component has 8,242 edges. To check the powers, start with the identity matrix. In each step replace each row by the sum of the old rows indexed by its outgoing edges in the large component. Use a zero row for a missing edge. Record the trace at every step and retain powers 80 and 85 for comparison. Since each row has at most two outgoing edges, entries through step 60 are at most $2^{60}$. Thereafter we check each new entry against $2^{61}$ and check the multiplications and trace sums for overflow. The results are
\begin{center}\small
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Value\\
\midrule
$\trc(\mathsf{B}^{80})$ & 9,112,740,622,975,750\\
$\trc(\mathsf{B}^{85})$ & 90,599,717,343,462,783\\
$\max_{i,j}(\mathsf{B}^{85})_{ij}$ & 2,878,681,118,773,498\\
$\min_{i,j}(999\mathsf{B}^{80}-100\mathsf{B}^{85})_{ij}$ & 89,347\\
\bottomrule
\end{tabular}
\end{center}
For \eqref{eq:base}, raise each trace plus four to the fifth power and compare the two integers directly. The largest ratio of left to right is less than $97/100$. The data file \code{bound.txt} gives the intermediate counts and all 85 traces. The programs \code{bound.cpp} and \code{verify.py} implement the matrix and scalar checks, respectively.
\end{proof}

\begin{proof}[Proof of the upper bounds in Theorem~\ref{th:main}]
Put $\lambda=999/100$ and $U_r=\trc(\mathsf{B}^r)+4$. By \eqref{eq:trace}, $R(r)\le U_r$. Multiplying \eqref{eq:step} by $\mathsf{B}^{r-80}$ and taking traces gives $U_{r+5}\le\lambda U_r$ for every $r\ge80$, since $\lambda>1$. Equation~\eqref{eq:base} now yields $R(n)<\lambda^{n/5}$ for every $n\ge25$.

For $3\le n\le24$, form the full graph of the $2^n$ words under $G$. Repeatedly remove vertices of indegree zero. The remaining vertices count $R(n)$ and the longest remaining cycle gives $P(n)$. For $6\le n\le24$ the largest $R(n)^5/\lambda^n$ occurs at $n=9$ with $R(9)=61$, and is below one. At sizes $3,4,5$ the maximum periods are $3,4,10$. The program \code{small.cpp} gives these counts. This proves both inequalities and the equality statement.
\end{proof}
\clearpage
\section{The census through 46 cells}\label{sec:census}
The two factors in \eqref{eq:order} compete. On 44 cells the largest relative period is 166, but the shift on a maximizing orbit has order 11. On 29 cells the first relative return takes 147 ticks and the shift has order 29.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.322cm,y=.018cm]
\foreach \y in {0,50,100,150}{
 \draw[deep!16] (2.6,\y)--(47.2,\y);
 \node[left,font=\scriptsize] at (2.6,\y) {$\y$};
}
\fill[deep!56] (3,0) rectangle ++(.76,1.00000000);
\fill[deep!56] (4,0) rectangle ++(.76,1.00000000);
\fill[deep!56] (5,0) rectangle ++(.76,2.00000000);
\fill[deep!56] (6,0) rectangle ++(.76,0.50000000);
\fill[deep!56] (7,0) rectangle ++(.76,1.00000000);
\fill[deep!56] (8,0) rectangle ++(.76,0.50000000);
\fill[deep!56] (9,0) rectangle ++(.76,1.00000000);
\fill[deep!56] (10,0) rectangle ++(.76,2.00000000);
\fill[deep!56] (11,0) rectangle ++(.76,7.00000000);
\fill[deep!56] (12,0) rectangle ++(.76,11.00000000);
\fill[deep!56] (13,0) rectangle ++(.76,1.00000000);
\fill[deep!56] (14,0) rectangle ++(.76,2.50000000);
\fill[deep!56] (15,0) rectangle ++(.76,18.00000000);
\fill[deep!56] (16,0) rectangle ++(.76,2.00000000);
\fill[deep!56] (17,0) rectangle ++(.76,14.00000000);
\fill[deep!56] (18,0) rectangle ++(.76,5.66666667);
\fill[rust] (19,0) rectangle ++(.76,43.00000000);
\node[above,font=\scriptsize] at (19.38,43.00000000) {19};
\fill[deep!56] (20,0) rectangle ++(.76,2.50000000);
\fill[deep!56] (21,0) rectangle ++(.76,9.00000000);
\fill[deep!56] (22,0) rectangle ++(.76,23.00000000);
\fill[deep!56] (23,0) rectangle ++(.76,30.00000000);
\fill[deep!56] (24,0) rectangle ++(.76,11.00000000);
\fill[deep!56] (25,0) rectangle ++(.76,5.00000000);
\fill[deep!56] (26,0) rectangle ++(.76,23.00000000);
\fill[sea] (27,0) rectangle ++(.76,29.00000000);
\node[above,font=\scriptsize] at (27.38,29.00000000) {27};
\fill[deep!56] (28,0) rectangle ++(.76,35.00000000);
\fill[rust] (29,0) rectangle ++(.76,147.00000000);
\node[above,font=\scriptsize] at (29.38,147.00000000) {29};
\fill[deep!56] (30,0) rectangle ++(.76,27.00000000);
\fill[deep!56] (31,0) rectangle ++(.76,42.00000000);
\fill[deep!56] (32,0) rectangle ++(.76,36.00000000);
\fill[deep!56] (33,0) rectangle ++(.76,30.00000000);
\fill[sea] (34,0) rectangle ++(.76,36.50000000);
\node[above,font=\scriptsize] at (34.38,36.50000000) {34};
\fill[deep!56] (35,0) rectangle ++(.76,28.00000000);
\fill[deep!56] (36,0) rectangle ++(.76,78.00000000);
\fill[deep!56] (37,0) rectangle ++(.76,50.00000000);
\fill[deep!56] (38,0) rectangle ++(.76,45.00000000);
\fill[deep!56] (39,0) rectangle ++(.76,61.00000000);
\fill[deep!56] (40,0) rectangle ++(.76,39.00000000);
\fill[sea] (41,0) rectangle ++(.76,88.00000000);
\node[above,font=\scriptsize] at (41.38,88.00000000) {41};
\fill[deep!56] (42,0) rectangle ++(.76,49.00000000);
\fill[deep!56] (43,0) rectangle ++(.76,143.00000000);
\node[above,font=\scriptsize] at (43.38,143.00000000) {43};
\fill[deep!56] (44,0) rectangle ++(.76,41.50000000);
\fill[sea] (45,0) rectangle ++(.76,134.00000000);
\node[above,font=\scriptsize] at (45.38,134.00000000) {45};
\fill[deep!56] (46,0) rectangle ++(.76,49.00000000);
\foreach \x in {3,10,15,20,25,30,35,40,46}{\node[below,font=\scriptsize] at (\x+.38,-3) {$\x$};}
\node[anchor=west,font=\small] at (3,127) {$P(n)/n$};
\node[below,font=\small] at (48,-2) {$n$};
\end{tikzpicture}
\caption{Height gives the period per cell. Numbers above bars are circumferences. Orange marks the two peaks at 19 and 29. Green marks the four sizes where the tile family attains $P(n)$.}\label{fig:peaks}
\end{figure}

\begin{table}[htbp]\centering\small
\caption{For each $n$, one orbit attaining $P(n)$ has relative period $q$ and left shift $d$. The maximum relative period over all orbits is $Q$.}\label{tab:census}
\renewcommand{\arraystretch}{1.06}
\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}rrrrr@{\hspace{9mm}}rrrrr@{}}
\toprule
$n$ & $P(n)$ & $q$ & $d$ & $Q$ & $n$ & $P(n)$ & $q$ & $d$ & $Q$\\
\midrule
\csname @@input\endcsname Census.tex
\bottomrule
\end{tabular}
\end{table}

In Table~\ref{tab:census} the four green rows come from $HB$, $HAB$, $HAAB$ and $HABB$. At $n=25$ the orbit with $q=79$ returns without shifting. An orbit with $q=5$ wins because the shift has order 25. At $n=29$ the word $\w{10101001111001101100110011000}$ attains $4263$. Of the $2^{29}$ initial words, $256{,}545{,}890$ eventually enter this one cycle.
\clearpage
\subsection{How the cycles were counted}
We enumerate one least integer representative per rotation class. Join each representative to the representative of its image. A directed cycle of length $q$ in this quotient gives a first relative return. Evolve one member for $q$ steps in the original coordinates, determine its least spatial period $w$ and left shift $d$, and use \eqref{eq:order}. The $qw$ labelled states above this quotient cycle form $\gcd(w,d)$ time cycles. To count basins, weight every initial rotation class by its own spatial period.

Through 29 cells we used all rotation classes. For a second enumeration through 46 cells we used a separate window filter. Starting with all 22-bit words, replace the set by the images under $\Phi$ of the 26-bit words whose five 22-bit factors all belong to the current set. Each periodic row has a periodic predecessor, so all its factors survive. The decreasing sets stabilize at 286,594 words. Test every cyclic window, wrapping as often as needed. A path leaving the retained set cannot form a cycle within it. Both enumerations give the same lists of orbits of full spatial period through 29 cells. Repeating a shorter word accounts for every smaller spatial period dividing $n$.

\subhead{One cycle among 219}
The direct labelled census on 19 cells gives the following totals. The last column includes the states on the cycles themselves.
\begin{center}\small
\begin{tabular}{@{}rrrr@{}}
\toprule
Period & Time cycles & Cyclic states & Initial states in their basins\\
\midrule
1 & 210 & 210 & 1,427\\
19 & 3 & 57 & 23,009\\
38 & 2 & 76 & 1,216\\
95 & 1 & 95 & 14,839\\
133 & 2 & 266 & 6,118\\
\textcolor{rust}{817} & 1 & 817 & \textcolor{rust}{477,679}\\
\midrule
Total & 219 & 1,521 & 524,288\\
\bottomrule
\end{tabular}
\end{center}
Under the uniform distribution the chance of starting on the 817-cycle is about $0.156\%$. The chance of eventually joining it is $91.11\%$.

\subhead{Reproduction}
The code and data follow the directory layout of the series repository at
\par\smallskip\noindent\project.\par\smallskip
\noindent From its root the following commands check the stored data, rebuild the upper bound and repeat the full census, respectively.
\begin{quote}\small\ttfamily
python papers/longwayhome/reproduce.py\\
python papers/longwayhome/reproduce.py --bound\\
python papers/longwayhome/reproduce.py --full
\end{quote}
The first command uses the Python standard library. The other two also use \code{g++} with C++17 support. We checked 14,230 pairs of cyclic lists with $2\le m\le12$ and $0\le s\le4$ by direct iteration, including lists with shorter rotation periods. These tests supplement the proof of Theorem~\ref{th:lists}.
\clearpage
\section{What the upper bound leaves open}
The equality at five cells gives $\max_{n\ge3}P(n)^{1/n}=10^{1/5}$, while $\limsup_{n\to\infty}P(n)^{1/n}\le(999/100)^{1/5}$. The latter bound still allows exponential growth. The sharp cubic estimate for the tile family comes from knowing how the marks move. For example, in Figure~\ref{fig:passage} almost all of the ordinary background stays still in the moving frame.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.171cm,y=-.114cm]
\fill[deep!6] (0,0) rectangle (45,49);
\input{Passage}
\foreach \y in {0,10,20,30,40,48}{\node[left,font=\scriptsize] at (-.3,\y+.45) {$\y$};}
\foreach \v/\name in {0/{$HABB$},25/{$BBAH$},34/{$BAHB$},43/{$AHBB$},48/{$HBBA$}}{
\draw[deep!50] (45.4,\v+.45)--(46.6,\v+.45);
\node[right,font=\scriptsize] at (46.6,\v+.45) {\name};}
\end{tikzpicture}
\caption{The first passage of Figure~\ref{fig:45} in the frame of $F$. Time runs downwards. Green marks occupied sites that were empty one row earlier in this frame. At the indicated times the tile words at right are read from the moving mark.}\label{fig:passage}
\end{figure}

\subhead{Can a single orbit grow faster than cubically?}
Counting periodic states alone faces a limitation. On $5m$ sites the two blocks $\w{10100}$ and $\w{10010}$ can be concatenated freely to give $2^m$ distinct fixed words. Every occupied site is isolated and every zero has an occupied neighbour. Thus $R(n)$ can grow exponentially even if every individual cycle has polynomial length. An upper bound of order $n^3$ would have to control how many rows can lie on the \emph{same} cycle.

\subhead{Why nineteen and twenty-nine?}
The two orange peaks in Figure~\ref{fig:peaks} are outside our construction. The smallest tile word is $HB$ on 27 cells, and no tile word fits 29. Can either peak be extended to a family of orbits of increasing least spatial period? What accounts for the large basin at nineteen?

\end{document}